\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage{setspace,enumitem,needspace,booktabs,placeins,xcolor}
\usepackage[colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\setlist[itemize]{leftmargin=*,itemsep=2pt,topsep=4pt}
\allowdisplaybreaks[1]
\numberwithin{equation}{section}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{theorem}[lemma]{Theorem}
\newtheorem{proposition}[lemma]{Proposition}
\newtheorem{corollary}[lemma]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[lemma]{Remark}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\dd}{\,\mathrm d}

\newcommand{\Rea}{\operatorname{Re}}

\newcommand{\dist}{\operatorname{dist}}
\newcommand{\avg}{\operatorname{avg}}
\newcommand{\cO}{\mathcal O}
\newcommand{\cG}{\mathcal G}
\newcommand{\cT}{\mathcal T}

\newcommand{\defi}[1]{\stackrel{\mathrm{def}}{=}\, #1}
\renewcommand{\mid}{\,:\,}

\begin{document}
\title[Sharp self-ambiguity on a disk]{Sharp self-ambiguity on a disk at large real exponents}
\author[R. Motta]{Ricardo Motta}
\address{BCAM -- Basque Center for Applied Mathematics, 48009 Bilbao, Spain; Universidad del Pa\'is Vasco/Euskal Herriko Unibertsitatea, 48080 Bilbao, Spain}
\email{rmachado@bcamath.org}
\author[J. P. G. Ramos]{Jo\~ao P. G. Ramos}
\address{IMPA -- Instituto Nacional de Matem\'atica Pura e Aplicada, Rio de Janeiro, Brazil}
\email{joao.ramos@impa.br}
\author[M. Sousa]{Mateus Sousa}
\address{BCAM -- Basque Center for Applied Mathematics, 48009 Bilbao, Spain}
\email{mcosta@bcamath.org}
\begin{abstract}
We show that on any disk centered at the origin, the standard Gaussian maximizes the $L^p$ norm of the ambiguity function among all functions of unit $L^2$ norm, for sufficiently large real $p$. The only maximizers of unit norm are the time-frequency shifts of the standard Gaussian, multiplied by constants of modulus one. Integer powers of the ambiguity function are averages of ambiguity functions at a dilated point, which reduces the problem to exponents near four on large disks. For such exponents, a function whose integral over the disk is at least that of the Gaussian almost attains equality in Lieb's inequality. A stability theorem of Neuman for the Gowers--Host--Kra norm shows that it is close to the Gaussians. We then compare the disk with ellipses of the same area and use a quadratic estimate near the Gaussians to obtain the sharp bound.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

\subsection{Background and main results}\label{subsec:background}

For $\varphi,\psi\in L^2(\R)$ and $z=(x,\xi)\in\R^2$ the symmetric ambiguity function is defined as
\begin{equation}\label{eq:ambiguity}
A_{\varphi,\psi}(x,\xi)=\int_\R\varphi\Bigl(t+\frac x2\Bigr)\overline{\psi\Bigl(t-\frac x2\Bigr)}\,e^{-2\pi i\xi t}\dd t,\qquad A_\varphi=A_{\varphi,\varphi}.
\end{equation}
The study of the ambiguity function goes back to Woodward \cite{Woodward}. By the Cauchy--Schwarz inequality $|A_f|\le\|f\|_2^2=A_f(0)$, so for a function of norm one the modulus $|A_f|$ is at most one and attains this value at the origin. On the other hand, by Moyal's formula the integral of $|A_f|^2$ over $\R^2$ equals $\|f\|_2^4$. Together they imply that $|A_f|^2$ cannot be concentrated on a set of area less than one, which is a form of the uncertainty principle. Uncertainty principles of Hardy, Beurling and Morgan type for the ambiguity function were obtained by Bonami, Demange and Jaming \cite{BDJ} and by Demange \cite{Demange}.

The sharp bound for the integral of $|A_f|^p$ over the whole plane is a theorem of Lieb \cite[Theorems~1 and~2]{Lieb90}. For $p\geq 2$ and every $f\in L^2(\R)$,
\begin{equation}\label{eq:lieb}
\int_{\R^2}|A_f|^p\le\frac2p\|f\|_2^{2p},
\end{equation}
and for $f\ne0$ equality holds if and only if $f$ is a Gaussian, that is, the exponential of a polynomial of degree two whose leading coefficient has negative real part. For $1\le p<2$ the inequality is reversed, under suitable integrability assumptions. Let
\begin{equation*}
g(t)=2^{1/4}e^{-\pi t^2}
\end{equation*}
be the standard Gaussian, normalized in $L^2(\R)$. Completing the square gives
\begin{equation}\label{eq:gaussian}
A_g(z)=a(z)\defi e^{-\pi|z|^2/2},\qquad \int_{B_R}a^p=\frac2p\bigl(1-e^{-\pi pR^2/2}\bigr),
\end{equation}
where $B_R=\{z\in\R^2\mid|z|<R\}$. In particular, $g$ attains equality in \eqref{eq:lieb}. Gaussians are extremal for many other sharp inequalities in harmonic analysis, see for instance \cite{Beckner,LiebGauss}.

At the exponent four, the integral of $|A_f|^4$ over the plane is the eighth power of the Gowers--Host--Kra norm $\|f\|_{U^3}$, see Lemma~\ref{lem:U3}. These norms were introduced by Gowers \cite{Gowers} in additive combinatorics, and the corresponding seminorms by Host and Kra \cite{HK} in ergodic theory. Eisner and Tao \cite{ET} determined the sharp constants and the extremal functions for these norms on Euclidean spaces, and Neuman \cite{Neuman} proved that functions with nearly maximal norm are close to the extremal functions.

For even exponents, \eqref{eq:lieb} goes back to Price and Hofstetter \cite{PH}, who also studied the integral of $|A_f|^2$ over subsets of $\R^2$. A natural refinement is to ask how much of the integral of $|A_f|^p$ can be concentrated on a given subset of the plane. Related concentration questions have also been considered in time-frequency analysis. For the integral of the Wigner transform over a set, $g$ is the maximizer on disks centered at the origin \cite{Flandrin,LO}. Flandrin conjectured that this integral over a convex set is at most $\|f\|_2^2$, and Delourme, Duyckaerts and Lerner \cite[Theorem~1.2]{DDL} showed that this fails for a square, see also the survey \cite{Lerner}. For the $L^p$ norm of the Wigner transform over a set of finite measure, maximizers exist by a theorem of Stra, Svela and Trapasso \cite[Theorem~1.1]{SST}.

If the second function in \eqref{eq:ambiguity} is fixed to be $g$, then $|A_{f,g}|$ is the modulus of the short-time Fourier transform of $f$ with respect to $g$ \cite[Chapter~3]{Grochenig}. For this function the question is answered, for every $p\ge2$ and every set of finite measure, by the local form of Lieb's inequality proved by Nicola and Tilli \cite[Theorem~5.2]{NT}. It states that for $2\le p<\infty$, for every measurable set $\Omega\subset\R^2$ of finite measure $|\Omega|$ and every $f\in L^2(\R)$,
\begin{equation}\label{eq:NT}
\int_\Omega|A_{f,g}|^p\le\frac2p\bigl(1-e^{-p|\Omega|/2}\bigr)\|f\|_2^p ,
\end{equation}
and that for $0<|\Omega|<\infty$ and $f\ne0$ equality holds if and only if $\Omega$ is, up to a null set, a disk centered at a point $(x_0,\xi_0)$ and $f(t)=c\,e^{2\pi i\xi_0t}g(t-x_0)$ with $c\in\C$. Stability versions were obtained by G\'omez, Guerra, Ramos and Tilli \cite[Theorem~1.1]{GGRT} for $p=2$, and by Frank, Nicola and Tilli \cite[Theorem~3]{FNT} for integrals over the whole plane. The proof of \eqref{eq:NT} follows the method of the Faber--Krahn inequality of Nicola and Tilli \cite[Theorems~1.1 and~1.2]{NT}, together with Lieb's inequality $\int_{\R^2}|A_{f,g}|^p\le\frac2p\|f\|_2^p$ for $p\ge2$, which goes back to Lieb's proof of a conjecture of Wehrl \cite{Lieb78}. The method uses the fact that $|A_{f,g}|$ is the product of $e^{-\pi|z|^2/2}$ and the modulus of an entire function, the Bargmann transform of $f$ \cite[Section~3.4]{Grochenig}. This structure comes from the choice of $g$ as the second function. In $A_f$ both functions vary with $f$, and the structure is not available.

For the ambiguity function $A_f$ itself, Nicola, Romero and Trapasso \cite[Theorem~1.1]{NRT} proved that for every measurable set $\Omega\subset\R^2$ of finite positive measure and every $1\le p<\infty$, the supremum of $\int_\Omega|A_f|^p$ over unit functions $f$ is attained, and the identification of the maximizers for balls was left open there. On the whole plane the equality cases of \eqref{eq:lieb} include, besides $g$, the dilations of $g$ and their products with quadratic phases. These operations change $A_f$ by a linear change of variables of determinant one, see \eqref{eq:dilation} below, and such a change of variables does not preserve the disks centered at the origin. Our main result shows that on such a disk only the time-frequency shifts of $g$ and their constant multiples remain extremal, for all large exponents.

\begin{theorem}\label{thm:main}
For every $R>0$ there is a finite $p_0(R)$ such that for every finite real $p\ge p_0(R)$ and every $f\in L^2(\R)$,
\begin{equation}\label{eq:main}
\|A_f\|_{L^p(B_R)}\le\left[\frac{2}{p}\bigl(1-e^{-\pi pR^2/2}\bigr)\right]^{1/p}\|f\|_2^2 .
\end{equation}
The constant is optimal, and the nonzero equality cases are exactly
\begin{equation}\label{eq:equality}
f(t)=c\,e^{2\pi i\xi_0t}g(t-x_0)\quad\text{for almost every }t\in\R,\qquad c\in\C\setminus\{0\},\quad x_0,\xi_0\in\R.
\end{equation}
One can take $p_0(R)\le C(1+R^{-2})$ with an absolute constant $C$.
\end{theorem}

The structure of our argument is close to the one used in our previous work \cite{MRS} on the sharp Fourier extension inequality on spheres at large real exponents, where the constant functions play the role of the Gaussian. In both problems a function close to the extremal functions is decomposed into an extremal function and an orthogonal remainder, and the terms of first order in the remainder cancel.

For $p=2$ the conclusion of Theorem~\ref{thm:main} holds on every disk $B_R$, for a different reason. The function $|A_f(z)|^2$ is an average of ambiguity functions of even functions evaluated at $\sqrt2\,z$, and the ambiguity function of an even function is a rescaled Wigner transform. Hence the case $p=2$ follows from Flandrin's theorem on the integral of the Wigner transform over disks centered at the origin \cite{Flandrin}, see also Lieb and Ostrover \cite[Theorem~1]{LO}. This was proved recently, in all dimensions, by Nicola \cite[Theorem~1]{Nicola}. Together with the exchange of exponent and radius in Lemma~\ref{lem:exchange}, it gives all even exponents.

\begin{corollary}[Even exponents]\label{cor:even}
For every integer $k\ge1$ and every $R>0$, the inequality \eqref{eq:main} holds with $p=2k$ for every $f\in L^2(\R)$, and the nonzero equality cases are exactly \eqref{eq:equality}.
\end{corollary}

\subsection{Scheme of the proofs}\label{subsec:scheme}

The proof of Theorem~\ref{thm:main} rests on two ideas. The first is that an integer power $A_f(z)^k$ of the ambiguity function is an average of ambiguity functions of other unit functions, evaluated at the point $\sqrt k\,z$. Jensen's inequality turns this into an exchange of exponent and radius. If the sharp inequality holds for the exponent $q$ on the disk of radius $\sqrt kR$, then it holds for the exponent $kq$ on the disk of radius $R$. This is Lemma~\ref{lem:exchange}. Consequently, it is enough to prove the sharp inequality for the exponents in an interval around one base exponent, on all sufficiently large disks.

We take the base exponent equal to four. On a large disk $B_L$, the integral of $a^q$ over the complement of $B_L$ is exponentially small as $L\to\infty$, so the problem is close to the same problem on the whole plane. At the exponent four, the problem on the whole plane is well understood. The integral of $|A_f|^4$ over $\R^2$ is given by an exact formula, which is Proposition~\ref{prop:fourth}, and it is the eighth power of $\|f\|_{U^3}$, so the theorems of Eisner--Tao and Neuman apply. On the whole plane, however, the maximizers are not only the functions in \eqref{eq:equality} but all Gaussians, that is, the dilations of $g$, multiplied by quadratic phases, translated and modulated. Dilations and quadratic phases change $A_f$ by a linear change of variables of determinant one. So they do not change integrals over the whole plane, but they do change the integral over a disk, which they replace by an ellipse of the same area.

The second idea is a decomposition near the Gaussians. A unit function $f$ close to the Gaussians can be written as
\begin{equation*}
f=Uf_h,\qquad f_h=\frac{g+h}{\sqrt{1+\|h\|_2^2}},\qquad A_{f_h}=\frac{a+\bigl(A_{h,g}+A_{g,h}\bigr)+A_h}{1+\|h\|_2^2},
\end{equation*}
where $U$ is a composition of a dilation, a multiplication by a quadratic phase, a time-frequency shift, and a multiplication by a unimodular constant, and $h$ is orthogonal to the Hermite functions of degree at most two. Thus $A_{f_h}$ is a multiple of $a$ plus a term linear in $h$ and a term quadratic in $h$, and the linear term has mean zero on every circle centered at the origin. Hence, in integrals over centered disks the terms of first order in $h$ cancel, and over the whole plane the terms of second order give a lower bound of order $\|h\|_2^2$ for the difference between $\frac2q$ and $\int_{\R^2}|A_f|^q$. This decomposition is the analogue of the one used in \cite[Lemma~3.2]{MRS} near the constant functions on the sphere.

The two ideas combine as follows. A unit function $f$ with $\int_{B_L}|A_f|^q\ge\int_{B_L}a^q$ on a large disk almost maximizes the integral of $|A_f|^q$ over the whole plane. By Neuman's theorem, it is close to the Gaussians, and in its decomposition $\|h\|_2^2$ is at most a constant times the integral of $a^q$ outside the disk. Undoing the dilation and the quadratic phase turns the disk into an ellipse of the same area, and the integral of $a^q$ outside such an ellipse is larger than outside the disk. Together with the cancellation on circles, this forces $h=0$ and the ellipse to be the disk.

\subsection{Statement on LLM usage}\label{subsec:llm}

The proof of Theorem~\ref{thm:main} grew out of ideas of the authors and several rounds of interaction with large language models (LLMs). Our starting point was to use integer powers of the ambiguity function to exchange exponent and radius, as in Lemma~\ref{lem:exchange}, and so to reduce all large exponents to a fixed interval of exponents on large disks. On large disks, the problem is close to the corresponding problem on the whole plane, and for exponents in a fixed interval a qualitative stability theorem at one exponent suffices. An earlier argument without this reduction needed stability estimates uniform in the exponent, and these required several deep results. The choice of the exponent four came out of our interaction with LLMs.

We also used LLMs in preparing and editing the manuscript. We take full responsibility for its contents.

\section{Preliminaries}\label{sec:prelim}

Throughout, a \emph{unit function} is a function $f\in L^2(\R)$ with $\|f\|_2=1$. The Fourier transform is normalized as $\widehat\varphi(\xi)=\int_\R\varphi(t)e^{-2\pi i\xi t}\dd t$.

\subsection{Time-frequency shifts and Gaussians}\label{subsec:symmetries}

We first describe the operations that map $g$ to the other Gaussians and their effect on the ambiguity function.

For $z=(x,\xi)\in\R^2$ the symmetric time-frequency shift is the unitary operator
\begin{equation}\label{eq:shift}
\rho(z)\varphi(t)=e^{2\pi i\xi(t-x/2)}\varphi(t-x),\qquad\text{so that}\qquad A_{\varphi,\psi}(z)=\langle\varphi,\rho(z)\psi\rangle .
\end{equation}
Thus $\rho(z)$ translates by $x$, modulates by $\xi$ and multiplies by the phase $e^{-\pi ix\xi}$, which makes the shift symmetric in the sense that $\rho(-z)=\rho(z)^{-1}=\rho(z)^*$, where $^*$ denotes the
adjoint on $L^2(\R)$. One checks directly that for $w=(x_1,\xi_1)$
\begin{equation}\label{eq:commutation}
\rho(w)\rho(z)\rho(w)^*=e^{2\pi i\sigma(z,w)}\rho(z),\qquad \sigma(z,w)=x\xi_1-x_1\xi .
\end{equation}
Applying \eqref{eq:commutation} with $-w$ in place of $w$ gives $\rho(w)^*\rho(z)\rho(w)=e^{-2\pi i\sigma(z,w)}\rho(z)$, and therefore
\begin{equation}\label{eq:shiftA}
A_{\rho(w)f}(z)=e^{2\pi i\sigma(z,w)}A_f(z).
\end{equation}
Thus a time-frequency shift of $f$ multiplies $A_f$ by a unimodular function and does not change $|A_f|$. Two further operations change $A_f$ by a linear change of variables of determinant one. For $b,c\in\R$ let $D_bf(t)=e^{b/2}f(e^bt)$ be the $L^2$-normalized dilation and $C_cf(t)=e^{i\pi ct^2}f(t)$ the multiplication by a quadratic phase. The identity $(t+\frac x2)^2-(t-\frac x2)^2=2xt$ and the substitution $t\mapsto e^{-b}t$ give
\begin{equation}\label{eq:dilation}
A_{C_cf}(x,\xi)=A_f(x,\xi-cx), \qquad A_{D_bf}(x,\xi)=A_f(e^bx,e^{-b}\xi).
\end{equation}
Let $U$ be a finite composition of time-frequency shifts, dilations, multiplications by quadratic phases, and multiplications by unimodular constants. We call such operators \emph{symmetries}. They are unitary operators on $L^2(\R)$. Combining \eqref{eq:shiftA} and \eqref{eq:dilation} with the fact that a unimodular constant does not change $A_f$, and noting that identities of the following form are preserved under composition, we obtain
\begin{equation}\label{eq:covariance}
A_{Uf}(z)=e^{i\ell(z)}A_f(Sz),
\end{equation}
with $S\in\mathrm{SL}_2(\R)$ and $\ell\colon\R^2\to\R$ linear, both depending only on $U$. In particular, since $|e^{i\ell(z)}|=1$ and the map $z\mapsto Sz$ preserves Lebesgue measure, we have $\int_{\R^2}|A_{Uf}|^q=\int_{\R^2}|A_f|^q$ for every $q$.

Applying the symmetries to the Gaussian $g$ produces the family
\begin{equation}\label{eq:gaussians}
\begin{split}
\cG&=\{Ug\mid U\text{ a symmetry}\}\\
&=\Bigl\{(2\alpha)^{1/4}e^{i\theta}e^{2\pi i\xi_0t}e^{-\pi(\alpha+i\beta)(t-x_0)^2}\mid\alpha>0,\ \beta,\theta,x_0,\xi_0\in\R\Bigr\},
\end{split}
\end{equation}
which consists of the Gaussians of norm one, in the sense recalled in Section~\ref{subsec:background}. Indeed, the symmetries map Gaussians of norm one to Gaussians of norm one. Conversely, completing the square writes every Gaussian of norm one as on the right of \eqref{eq:gaussians}, with real $x_0$ and $\xi_0$ because $\alpha>0$. Such a function equals $e^{i(\theta+\pi x_0\xi_0)}\rho(z_0)D_bC_cg$ with $z_0=(x_0,\xi_0)$, $e^{2b}=\alpha$ and $c=-\beta/\alpha$, since then $D_bC_cg(t)=(2\alpha)^{1/4}e^{-\pi(\alpha+i\beta)t^2}$. By \eqref{eq:covariance}, every $f\in\cG$ satisfies $|A_f|=a\circ S$ for some $S\in\mathrm{SL}_2(\R)$. The time-frequency shifts of $g$, multiplied by unimodular constants, form the family
\begin{equation}\label{eq:orbit}
\cO=\bigl\{e^{i\theta}\rho(z_0)g\mid\theta\in\R,\ z_0\in\R^2\bigr\},
\end{equation}
and by \eqref{eq:shiftA} every $\varphi=e^{i\theta}\rho(w)g$ in $\cO$ satisfies
\begin{equation}\label{eq:orbitA}
A_\varphi(z)=e^{2\pi i\sigma(z,w)}a(z),
\end{equation}
so that $|A_\varphi|=a$. We write $\dist(f,\cG)=\inf_{G\in\cG}\|f-G\|_2$.

\subsection{Moyal's formula}\label{subsec:moyal}

Most computations over the whole plane below rest on the following orthogonality relations, which are those of the short-time Fourier transform \cite[Section~3.2]{Grochenig} written for the ambiguity function.

\begin{lemma}[Moyal's formula]\label{lem:moyal}
For $\varphi_1,\psi_1,\varphi_2,\psi_2\in L^2(\R)$,
\begin{equation}\label{eq:moyal}
\int_{\R^2}A_{\varphi_1,\psi_1}\,\overline{A_{\varphi_2,\psi_2}}=\langle\varphi_1,\varphi_2\rangle\,\overline{\langle\psi_1,\psi_2\rangle}.
\end{equation}
In particular $\|A_{\varphi,\psi}\|_{L^2(\R^2)}=\|\varphi\|_2\|\psi\|_2$, and
\begin{equation}\label{eq:bilinear}
\|A_{\varphi,\psi}\|_{L^q(\R^2)}\le\|\varphi\|_2\|\psi\|_2\qquad(2\le q\le\infty).
\end{equation}
\end{lemma}
\begin{proof}
For Schwartz functions, Plancherel's theorem in $\xi$ turns the left side of \eqref{eq:moyal} into
\begin{equation*}
\int_\R\int_\R\varphi_1\Bigl(t+\frac x2\Bigr)\overline{\psi_1\Bigl(t-\frac x2\Bigr)}\,\overline{\varphi_2\Bigl(t+\frac x2\Bigr)}\psi_2\Bigl(t-\frac x2\Bigr)\dd t\dd x ,
\end{equation*}
and the change of variables $(t+\frac x2,t-\frac x2)$, of Jacobian one, factors this integral. Density extends the formula to $L^2(\R)$. The Cauchy--Schwarz inequality in \eqref{eq:ambiguity} gives $\|A_{\varphi,\psi}\|_\infty\le\|\varphi\|_2\|\psi\|_2$, and \eqref{eq:bilinear} follows by H\"older's inequality.
\end{proof}

For a unit function $f$ and $q\ge2$ we write
\begin{equation}\label{eq:Iq}
I_q(f)=\int_{\R^2}|A_f|^q .
\end{equation}
By \eqref{eq:bilinear}, $I_q(f)\le1$, and by \eqref{eq:covariance}, $I_q(Uf)=I_q(f)$ for every symmetry $U$.

\subsection{Hermite functions and the cancellation on circles}\label{subsec:hermite}

The terms of first order in the proof of Theorem~\ref{thm:main} cancel because, for $h\perp g$, the function $A_{h,g}+A_{g,h}$ has mean zero on every circle centered at the origin. We derive this from the ambiguity functions of the Hermite functions.

Let $(h_n)_{n\ge0}$ be the Hermite functions, normalized in $L^2(\R)$ so that $h_0=g$, that is,
\begin{equation*}
h_n(t)=\frac{2^{1/4}}{\sqrt{2^nn!}}H_n\bigl(\sqrt{2\pi}\,t\bigr)e^{-\pi t^2},
\end{equation*}
where $H_n$ is the Hermite polynomial of degree $n$. They form an orthonormal basis of $L^2(\R)$, see \cite[Section~3.4]{Grochenig}. The generating function of the Hermite polynomials \cite[(18.12.15)]{DLMF} gives
\begin{equation}\label{eq:hermite}
E_w(t)\defi \sum_{n\ge0}h_n(t)\frac{w^n}{\sqrt{n!}}=g(t)\,e^{2\sqrt\pi\,tw-w^2/2}\qquad(w\in\C),
\end{equation}
and the series converges in $L^2(\R)$. For $z=(x,\xi)$ we write $\zeta=\sqrt\pi(x-i\xi)$. In polar coordinates $z=r(\cos\theta,\sin\theta)$ this is $\zeta=\sqrt\pi\,re^{-i\theta}$.

\begin{lemma}[Hermite functions and the ambiguity function]\label{lem:hermite}
For $n\ge0$ and $z\in\R^2$,
\begin{equation*}
A_{h_n,g}(z)=\frac{a(z)\,\zeta^n}{\sqrt{n!}},\qquad A_{g,h_n}(z)=\frac{a(z)\,(-\overline\zeta)^n}{\sqrt{n!}} .
\end{equation*}
\end{lemma}
\begin{proof}
Let $v\in\C$. Up to the constant factor $\sqrt2$, the function $E_v(t+\frac x2)g(t-\frac x2)e^{-2\pi i\xi t}$ is the exponential of $-2\pi t^2+bt-\frac{\pi x^2}2+\sqrt\pi xv-\frac{v^2}2$, where $b=2\sqrt\pi v-2\pi i\xi$. Collecting terms gives $A_{E_v,g}=a\,e^{v\zeta}$, because $\int e^{-2\pi t^2+bt}\dd t=2^{-1/2}e^{b^2/(8\pi)}$. On the other hand $A_{E_v,g}=\sum_nA_{h_n,g}v^n/\sqrt{n!}$, because the series \eqref{eq:hermite} converges in $L^2(\R)$ and $|A_{\varphi,g}|\le\|\varphi\|_2$. Comparing the coefficients of $v^n$ gives the first formula. The second follows in the same way from $A_{g,E_w}=a\,e^{-\overline w\,\overline\zeta}$.
\end{proof}

By Lemma~\ref{lem:hermite}, $A_{h_n,g}$ and $A_{g,h_n}$ are radial functions times $e^{-in\theta}$ and $e^{in\theta}$. For $n\ge1$ they have mean zero on every circle centered at the origin. For $h\in L^2(\R)$ put
\begin{equation}\label{eq:Lh}
\dot A_h\defi A_{h,g}+A_{g,h},\qquad\text{so that}\qquad A_{g+\varepsilon h}=a+\varepsilon\dot A_h+\varepsilon^2A_h\quad(\varepsilon\in\R).
\end{equation}
If $h\perp g$, we expand $h=\sum_{n\ge1}c_nh_n$. Then $\dot A_h=a\sum_{n\ge1}\bigl(c_n\zeta^n+\overline{c_n}(-\overline\zeta)^n\bigr)/\sqrt{n!}$, and the series converges uniformly, because $|A_{\varphi,g}|+|A_{g,\varphi}|\le2\|\varphi\|_2$. Each term has mean zero on every circle centered at the origin, and therefore
\begin{equation}\label{eq:angular}
\int_{\R^2}\Phi\,\dot A_h=0\qquad\text{for every radial integrable }\Phi\text{ and every }h\perp g .
\end{equation}
We call this the \emph{angular cancellation}. Against a radial weight such as the indicator function of a centered disk, the first variation of $A_f$ at $f=g$ in the direction of any $h\perp g$ integrates to zero. For the same reason the integral over a centered disk of the cross Wigner transform of two different Hermite functions vanishes, which is \cite[Lemma~2.1]{LO}.

In Section~\ref{subsec:four} the integral of $|A_f|^4$ is expressed through the function $f\bigl(\frac{u+v}{\sqrt2}\bigr)f\bigl(\frac{u-v}{\sqrt2}\bigr)$, which is $f(t_1)f(t_2)$ written in the rotated variables $u=\frac{t_1+t_2}{\sqrt2}$ and $v=\frac{t_1-t_2}{\sqrt2}$. For $f=g+\varepsilon h_n$, the next lemma computes the terms of order zero and one in $\varepsilon$ of this function.

\begin{lemma}[Addition formula]\label{lem:addition}
$g\bigl(\frac{u+v}{\sqrt2}\bigr)g\bigl(\frac{u-v}{\sqrt2}\bigr)=g(u)g(v)$, and for $n\ge0$
\begin{equation*}
h_n\Bigl(\frac{u+v}{\sqrt2}\Bigr)g\Bigl(\frac{u-v}{\sqrt2}\Bigr)+g\Bigl(\frac{u+v}{\sqrt2}\Bigr)h_n\Bigl(\frac{u-v}{\sqrt2}\Bigr)=2^{1-n/2}\sum_{\substack{0\le j\le n\\ j\ \mathrm{even}}}\sqrt{\binom nj}\,h_{n-j}(u)h_j(v).
\end{equation*}
\end{lemma}
\begin{proof}
The first identity is the rotation invariance of $e^{-\pi(t_1^2+t_2^2)}$. By \eqref{eq:hermite}
\begin{equation*}
E_w\Bigl(\frac{u+v}{\sqrt2}\Bigr)g\Bigl(\frac{u-v}{\sqrt2}\Bigr)=E_{w/\sqrt2}(u)E_{w/\sqrt2}(v) \  \text{ and } \  g\Bigl(\frac{u+v}{\sqrt2}\Bigr)E_w\Bigl(\frac{u-v}{\sqrt2}\Bigr)=E_{w/\sqrt2}(u)E_{-w/\sqrt2}(v).   
\end{equation*}
The result follows by adding and comparing the coefficients of $w^n$ to give the formula, since $1+(-1)^j$ vanishes for every odd $j$.
\end{proof}

\subsection{The Gowers--Host--Kra norm \texorpdfstring{$U^3$}{U3}}\label{subsec:ghk}

The proof of Theorem~\ref{thm:main} uses one deep result from the literature, a stability theorem for the Gowers--Host--Kra norm $U^3$ on $\R$. On $\R$ we use the normalization of Eisner and Tao \cite[Definition~1.1]{ET}, in which the norms are defined recursively by $\|f\|_{U^1}=|\int_\R f|$ and
\begin{equation}\label{eq:U3}
\|f\|_{U^{k+1}}^{2^{k+1}}=\int_\R\|\Delta_yf\|_{U^k}^{2^k}\dd y,\qquad \Delta_yf(t)=f(t+y)\overline{f(t)}.
\end{equation}
For $k=1$ this gives $\|\varphi\|_{U^2}=\|\widehat\varphi\|_{L^4(\R)}$, see \cite[equation~(3)]{ET}. The ambiguity function enters through the following identity, which is a direct consequence of these definitions.

\begin{lemma}[The fourth power and the $U^3$ norm]\label{lem:U3}
For every $f\in L^2(\R)$,
\begin{equation*}
\|f\|_{U^3}^8=\int_{\R^2}|A_f|^4 .
\end{equation*}
\end{lemma}
\begin{proof}
For $f\in L^2(\R)$ and $y\in\R$ we have $\Delta_yf\in L^1(\R)$, and the substitution $t=s-\frac y2$ gives $\widehat{\Delta_yf}(\xi)=e^{\pi iy\xi}A_f(y,\xi)$. Hence $\|\Delta_yf\|_{U^2}^4=\int_\R|A_f(y,\xi)|^4\dd\xi$, and \eqref{eq:U3} with $k=2$ gives the identity.
\end{proof}

Eisner and Tao \cite[Theorem~1.12]{ET} determined the sharp constant in $\|f\|_{U^k(\R^n)}\le C\|f\|_{L^{p_k}(\R^n)}$, $p_k=2^k/(k+1)$, and showed that for $k\ge2$ the extremal functions are $c\,e^{-(x-x_0)\cdot M(x-x_0)}e^{2\pi i\phi(x)}$ with $c\in\C$, $x_0\in\R^n$, a positive definite matrix $M$ and a real polynomial $\phi$ of degree less than $k$. Neuman \cite[Theorem~1.1]{Neuman} proved that a function for which this inequality is almost an equality is close to an extremal function. We use the case $k=3$, $n=1$, where $p_3=2$, the sharp constant is $2^{-1/8}$, and the extremal functions are the multiples of the functions in $\cG$.

\begin{proposition}[Eisner--Tao, Neuman]\label{prop:ETN}
    The following statements hold.
\begin{enumerate}
\item[$(a)$] For every $f\in L^2(\R)$, $\|f\|_{U^3}\le2^{-1/8}\|f\|_2$, and equality holds if and only if $f=cG$ with $c\in\C$ and $G\in\cG$ \textup{\cite[Theorem~1.12]{ET}}.
\item[$(b)$] For every $\varepsilon_1>0$ there is $\delta_1\in(0,1)$ such that every $f\in L^2(\R)$ with $\|f\|_{U^3}\ge(1-\delta_1)2^{-1/8}\|f\|_2$ satisfies $\|f-cG\|_2\le\varepsilon_1\|f\|_2$ for some $c\in\C$ and $G\in\cG$ \textup{\cite[Theorem~1.1]{Neuman}}.
\end{enumerate}
\end{proposition}

By Lemma~\ref{lem:U3}, the inequality in $(a)$ says that $I_4(f)\le\frac12$ for every unit function $f$, with equality for $f=g$ by \eqref{eq:gaussian}. Proposition~\ref{prop:fourth} below gives a direct proof of this inequality. The proof of Theorem~\ref{thm:main} uses only the stability statement $(b)$.

\section{Proof of Theorem~\ref{thm:main}}\label{sec:proof-main}

We first show that integer powers of the ambiguity function allow us to exchange exponent and radius. This reduces Theorem~\ref{thm:main} to Proposition~\ref{prop:four}, which concerns exponents near four on large disks. Sections~\ref{subsec:four} to~\ref{subsec:disk} prove Proposition~\ref{prop:four}. Section~\ref{subsec:four} studies the integral of $|A_f|^4$ over the plane, Section~\ref{subsec:decomposition} studies the integral of $|A_f|^q$ over the plane for functions close to the Gaussians, and Section~\ref{subsec:disk} passes from the plane to the disk. Section~\ref{subsec:even} proves Corollary~\ref{cor:even}.

\subsection{Integer powers and the reduction to exponents near four}\label{subsec:reduction}

\subsubsection{Exchanging exponent and radius}

The next lemma shows that the sharp inequality for an exponent $q$ on a disk implies the sharp inequality for the exponent $kq$ on a smaller disk, for every integer $k\ge1$.

\begin{lemma}[Exponent and radius]\label{lem:exchange}
Let $R>0$, let $k\ge1$ be an integer and $q>1$. Suppose that $\int_{B_{\sqrt kR}}|A_\varphi|^q\le\int_{B_{\sqrt kR}}a^q$ for every unit $\varphi$, with equality only for $\varphi\in\cO$. Then $\int_{B_R}|A_f|^{kq}\le\int_{B_R}a^{kq}$ for every unit $f$, with equality only for $f\in\cO$.
\end{lemma}
\begin{proof}
The case $k=1$ is the hypothesis, so let $k\ge2$ and let $f$ be a unit function. We first write $A_f^k$ as the average \eqref{eq:slice-k} below, then apply Jensen's inequality to it, and finally analyze the case of equality. Taking the $k$-th power of \eqref{eq:ambiguity} we get the absolutely convergent integral
\begin{equation*}
A_f(x,\xi)^k=\int_{\R^k}\prod_{j=1}^kf\Bigl(t_j+\frac x2\Bigr)\overline{f\Bigl(t_j-\frac x2\Bigr)}\,e^{-2\pi i\xi(t_1+\dots+t_k)}\dd t .
\end{equation*}
We write $t_j=m+y_j$, where $m=\frac1k(t_1+\dots+t_k)$ is the mean, so that $y_1+\dots+y_k=0$. We take $m,y_1,\dots,y_{k-1}$ as new variables, with $y_k=-(y_1+\dots+y_{k-1})$, and this linear change of variables has Jacobian $k$. The translations $t_j\mapsto t_j\pm\frac x2$ change only $m$, and $t_1+\dots+t_k=km$. So, with
\begin{equation*}
P_y(m)=f(m+y_1)f(m+y_2)\cdots f(m+y_k),\qquad y=(y_1,\dots,y_{k-1})\in\R^{k-1},
\end{equation*}
Fubini's theorem and \eqref{eq:ambiguity} give
\begin{equation*}
A_f(x,\xi)^k=k\int_{\R^{k-1}}\int_\R P_y\Bigl(m+\frac x2\Bigr)\overline{P_y\Bigl(m-\frac x2\Bigr)}e^{-2\pi ik\xi m}\dd m\dd y=k\int_{\R^{k-1}}A_{P_y}(x,k\xi)\dd y .
\end{equation*}
Let $Q_y=D_bP_y$ be the dilation of $P_y$ with $e^b=k^{-1/2}$. By \eqref{eq:dilation}, $A_{Q_y}(\sqrt kz)=A_{P_y}(x,k\xi)$. The same change of variables gives $k\int\|Q_y\|_2^2\dd y=k\int\|P_y\|_2^2\dd y=\|f\|_2^{2k}=1$, so $\nu(y)=k\|Q_y\|_2^2$ is a probability density on $\R^{k-1}$. Let $Y=\{y\in\R^{k-1}\mid\nu(y)>0\}$. For $y\in Y$ we put $\varphi_y=Q_y/\|Q_y\|_2$, a unit function, and we obtain
\begin{equation}\label{eq:slice-k}
A_f(z)^k=\int_Y\nu(y)\,A_{\varphi_y}(\sqrt k\,z)\dd y .
\end{equation}
By Jensen's inequality for the convex function $|\cdot|^q$ on $\C$,
\begin{equation*}
|A_f(z)|^{kq}=\Bigl|\int_Y\nu(y)A_{\varphi_y}(\sqrt kz)\dd y\Bigr|^q\le\int_Y\nu(y)\,|A_{\varphi_y}(\sqrt kz)|^q\dd y .
\end{equation*}
Integrating over $B_R$ and substituting $w=\sqrt kz$, of Jacobian $k$, gives
\begin{equation}\label{eq:multiplek}
\int_{B_R}|A_f|^{kq}\le\frac1k\int_Y\nu(y)\int_{B_{\sqrt kR}}|A_{\varphi_y}|^q\dd y\le\frac1k\int_{B_{\sqrt kR}}a^q=\int_{B_R}a^{kq},
\end{equation}
where the last equality uses $a(\sqrt kz)=a(z)^k$.

Suppose now that equality holds. Then both inequalities in \eqref{eq:multiplek} are equalities. By the second one and the equality cases in the hypothesis, $\varphi_y\in\cO$ for almost every $y$, so by the formula \eqref{eq:orbitA} for the ambiguity functions of the functions in $\cO$ there are points $z_y\in\R^2$ with $A_{\varphi_y}(\sqrt kz)=e^{2\pi i\sigma(\sqrt kz,z_y)}a(z)^k$. By the first one and continuity, Jensen's inequality is an equality at every $z\in B_R$. By strict convexity, $A_{\varphi_y}(\sqrt kz)$ is then independent of $y$ outside a null set, which can be taken independent of $z$ by means of a countable dense subset of $B_R$. For two indices $y,\tilde y$ outside this null set, $\sigma(\sqrt kz,z_y-z_{\tilde y})$ is then a continuous function of $z\in B_R$ with integer values that vanishes at the origin, so $z_y=z_{\tilde y}$. Call this common point $z_*$ and put $\varphi_*=\rho(z_*/\sqrt k)g$. By \eqref{eq:slice-k}, $A_f(z)^k=e^{2\pi i\sigma(\sqrt kz,z_*)}a(z)^k=A_{\varphi_*}(z)^k$ for every $z\in\R^2$. The continuous function $A_f/A_{\varphi_*}$ takes values in the $k$-th roots of unity and equals one at the origin, so $A_f=A_{\varphi_*}$, and Moyal's formula gives $|\langle f,\varphi_*\rangle|^2=\int_{\R^2}|A_{\varphi_*}|^2=1$. Hence $f$ is a unimodular multiple of $\varphi_*$, that is, $f\in\cO$.
\end{proof}

\subsubsection{Reduction to exponents near four}\label{subsec:near-four}

We now fix the base exponent four. Lemma~\ref{lem:exchange} replaces the exponent $p=kq$ on $B_R$ by the exponent $q=p/k$ on $B_{\sqrt kR}$. For a large exponent $p$ we take the largest integer $k$ with $p/k\ge4$. Then $p/k$ is close to four and the disk $B_{\sqrt kR}$ is large. So Theorem~\ref{thm:main} follows from the sharp inequality for exponents near four on large disks, which is the next proposition.

\begin{proposition}[Exponents near four on large disks]\label{prop:four}
There are absolute constants $L_*>0$ and $\eta\in(0,\frac12]$ such that for every $L\ge L_*$, every real $q$ with $|q-4|\le\eta$ and every unit $f$, $\int_{B_L}|A_f|^q\le\int_{B_L}a^q$, with equality only for $f\in\cO$.
\end{proposition}

\begin{proof}[Proof of Theorem~\ref{thm:main} from Proposition~\ref{prop:four}]
Let $R>0$ and put
\begin{equation*}
p_0(R)=4\max\Bigl\{\Bigl\lceil\tfrac4\eta\Bigr\rceil,\Bigl\lceil\tfrac{L_*^2}{R^2}\Bigr\rceil\Bigr\}\le4\Bigl(\tfrac4\eta+\tfrac{L_*^2}{R^2}+2\Bigr)\le C(1+R^{-2}).
\end{equation*}
For $p\ge p_0(R)$ the integer $k=\lfloor p/4\rfloor$ satisfies $k\ge4/\eta$ and $k\ge L_*^2/R^2$, and $q=p/k$ satisfies $4\le q<4+\frac4k$. Hence $|q-4|\le\eta$ and $\sqrt k\,R\ge L_*$, so Proposition~\ref{prop:four} on the disk $B_{\sqrt kR}$ with the exponent $q$ is exactly the hypothesis of Lemma~\ref{lem:exchange}. The lemma gives $\int_{B_R}|A_f|^p\le\int_{B_R}a^p$ for every unit $f$, with equality only for $f\in\cO$. Every $f\in\cO$ attains equality, since $|A_f|=a$. By \eqref{eq:gaussian} and the homogeneity $A_{cf}=|c|^2A_f$, this is \eqref{eq:main}, and the nonzero equality cases are the functions $c\,\rho(z_0)g$ with $c\ne0$ and $z_0\in\R^2$, that is, the functions \eqref{eq:equality}.
\end{proof}

\subsection{The fourth power over the plane}\label{subsec:four}

In this subsection we explain why we take four as the base exponent. Proposition~\ref{prop:fourth} computes the deficit $\frac12-I_4(f)$ exactly, and Section~\ref{subsec:decomposition} uses it to prove a quadratic lower bound for $\frac2q-I_q(f)$ near the Gaussians. Proposition~\ref{prop:neuman} is the stability theorem of Neuman written in terms of $I_4$, and Section~\ref{subsec:disk} uses it to show that a unit function satisfying \eqref{eq:large} below is close to the Gaussians.

\subsubsection{An identity for the fourth power}

For $k=2$ the computation in the proof of Lemma~\ref{lem:exchange} is more natural in the rotated variables $u=\frac{t_1+t_2}{\sqrt2}=\sqrt2\,m$ and $v=\frac{t_1-t_2}{\sqrt2}$, in which the Gaussian $g(t_1)g(t_2)$ is again the product $g(u)g(v)$. In these variables the function $f(t_1)f(t_2)$ becomes
\begin{equation}\label{eq:F}
F_f(u,v)=f\Bigl(\frac{u+v}{\sqrt2}\Bigr)f\Bigl(\frac{u-v}{\sqrt2}\Bigr).
\end{equation}
The translations $t_j\mapsto t_j\pm\frac x2$ change $u$ by $\pm\frac x{\sqrt2}$ and leave $v$ unchanged, and $t_1+t_2=\sqrt2\,u$. The rotation has Jacobian one, so Fubini's theorem gives
\begin{equation}\label{eq:slice-two}
A_f(z)^2=\int_\R A_{F_f(\cdot,v)}(\sqrt2\,z)\dd v,\qquad\int_\R\|F_f(\cdot,v)\|_2^2\dd v=\|f\|_2^4 ,
\end{equation}
where $A_{F_f(\cdot,v)}$ is the ambiguity function of the slice $u\mapsto F_f(u,v)$. Thus $A_f(z)^2$ is an integral of ambiguity functions of the slices, and Moyal's formula computes the integral of the square of its modulus in terms of the inner products of the slices. This gives the following identity.

\begin{proposition}[The deficit at the exponent four]\label{prop:fourth}
For every unit function $f$ and $F=F_f$,
\begin{equation}\label{eq:fourth}
\frac12-I_4(f)=\frac14\int_{\R^4}\bigl|F(u_1,v_1)F(u_2,v_2)-F(u_1,v_2)F(u_2,v_1)\bigr|^2\dd u_1\dd u_2\dd v_1\dd v_2 .
\end{equation}
In particular $I_4(f)\le\frac12$, with equality if and only if $F_f(u,v)=\varphi(u)\psi(v)$ for almost every $(u,v)\in\R^2$, for some functions $\varphi,\psi$.
\end{proposition}
\begin{proof}
For $v_1,v_2\in\R$ we write $\langle F(\cdot,v_1),F(\cdot,v_2)\rangle=\int_\R F(u,v_1)\overline{F(u,v_2)}\dd u$ for the inner product of two slices. By \eqref{eq:slice-two}, the substitution $w=\sqrt2z$ and Moyal's formula,
\begin{equation*}
\begin{aligned}
I_4(f)&=\int\Bigl|\int A_{F(\cdot,v)}(\sqrt2z)\dd v\Bigr|^2\dd z=\frac12\iint\Bigl(\int A_{F(\cdot,v_1)}\overline{A_{F(\cdot,v_2)}}\dd w\Bigr)\dd v_1\dd v_2\\
&=\frac12\iint\bigl|\langle F(\cdot,v_1),F(\cdot,v_2)\rangle\bigr|^2\dd v_1\dd v_2.
\end{aligned}
\end{equation*}
Fubini's theorem applies here, because
\begin{equation*}
\int_{\R^2}|A_\varphi|\,|A_\psi|\le\|\varphi\|_2^2\|\psi\|_2^2\qquad\text{and}\qquad\iint\|F(\cdot,v_1)\|_2^2\,\|F(\cdot,v_2)\|_2^2\dd v_1\dd v_2=1 .
\end{equation*}
On the other hand, expanding the square in \eqref{eq:fourth} and using $\|F\|_2=1$, the right side of \eqref{eq:fourth} equals
\begin{equation*}
\frac14\Bigl(2-2\iint\langle F(\cdot,v_1),F(\cdot,v_2)\rangle\langle F(\cdot,v_2),F(\cdot,v_1)\rangle\dd v_1\dd v_2\Bigr),
\end{equation*}
and $\langle F(\cdot,v_2),F(\cdot,v_1)\rangle$ is the complex conjugate of $\langle F(\cdot,v_1),F(\cdot,v_2)\rangle$. This proves \eqref{eq:fourth}. If the right side vanishes, then for almost every $(u_2,v_2)$ with $F(u_2,v_2)\ne0$ we have $F(u_1,v_1)=F(u_1,v_2)F(u_2,v_1)/F(u_2,v_2)$ for almost every $(u_1,v_1)$, so $F$ is a product. The converse is clear.
\end{proof}

\subsubsection{Functions with almost maximal fourth power}

We now write the stability theorem of Neuman, Proposition~\ref{prop:ETN}$(b)$, in terms of $I_4$ and of the distance to $\cG$.

\begin{proposition}[Stability at the exponent four]\label{prop:neuman}
For every $\varepsilon>0$ there is $\delta>0$ such that every unit function $f$ with $I_4(f)\ge\frac12-\delta$ satisfies $\dist(f,\cG)<\varepsilon$.
\end{proposition}
\begin{proof}
We may assume $\varepsilon\le1$. Let $\delta_1$ be given by Proposition~\ref{prop:ETN}$(b)$ for $\varepsilon_1=\frac\varepsilon3$, and put $\delta=\frac{\delta_1}2$. By Lemma~\ref{lem:U3}, a unit function $f$ with $I_4(f)\ge\frac12-\delta=\frac12(1-\delta_1)$ satisfies the inequalities $\|f\|_{U^3}=I_4(f)^{1/8}\ge2^{-1/8}(1-\delta_1)^{1/8}\ge(1-\delta_1)2^{-1/8}$, so $\|f-cG\|_2\le\frac\varepsilon3$ for some $c\in\C$ and $G\in\cG$. Since $\|G\|_2=\|f\|_2=1$, we have $\bigl||c|-1\bigr|\le\|f-cG\|_2\le\frac\varepsilon3<1$. Hence $c\ne0$, the function $\frac c{|c|}G$ belongs to $\cG$, and $\|f-\frac c{|c|}G\|_2\le\|f-cG\|_2+\bigl||c|-1\bigr|\le\frac{2\varepsilon}3<\varepsilon$.
\end{proof}

\subsection{A decomposition near the Gaussians}\label{subsec:decomposition}

The integral $I_q$ does not change under the symmetries, by \eqref{eq:covariance}, and at the exponent four its maximizers are the functions in $\cG$. Near $\cG$ it can therefore control only the distance from $f$ to $\cG$. We apply a symmetry to $f$ so that $g$ becomes a Gaussian nearest to the result, and we write
\begin{equation}\label{eq:normalform}
f=Uf_h,\qquad f_h=\frac{g+h}{\sqrt{1+\|h\|_2^2}},
\end{equation}
with a symmetry $U$ and a function $h$ orthogonal to $h_0$, $h_1$ and $h_2$. The derivatives at $s=0$ of the curves $e^{is}g$, $\rho(s,0)g$, $\rho(0,s)g$, $D_sg$, $C_sg$ and $(1+s)g$ are functions of the form $P(t)g(t)$ with a polynomial $P$ of degree at most two, and their linear combinations are exactly the linear combinations of $h_0$, $h_1$ and $h_2$. The orthogonality of $h$ to these three functions is the first-order condition for $g$ to be a Gaussian nearest to $f$. The decomposition \eqref{eq:normalform} is the analogue, near the Gaussians, of the decomposition $(1+t\psi)/\sqrt{1+t^2}$, with $\psi$ orthogonal to the constants, used in \cite[Lemma~3.2]{MRS} for functions on the sphere close to the constant functions.

In this form, \eqref{eq:Lh} gives
\begin{equation*}
A_{f_h}=\frac{a+\dot A_h+A_h}{1+\|h\|_2^2},
\end{equation*}
where $\dot A_h$ is linear and $A_h$ is quadratic in $h$. Since $h\perp g$, the angular cancellation \eqref{eq:angular} shows that $\dot A_h$ does not contribute to first order to integrals of $|A_{f_h}|^q$ against radial weights. Over the whole plane the terms of second order give a quadratic lower bound for the deficit $\frac2q-I_q(f)$, which is part $(b)$ of the next proposition.

\begin{proposition}[Decomposition and quadratic lower bound near the Gaussians]\label{prop:decomposition}
There are absolute constants $\varepsilon_0,r_0\in(0,1]$ and $\eta_0\in(0,\frac12]$ with the following properties.
\begin{enumerate}
\item[$(a)$] \emph{Decomposition.} Every unit function $f$ with $\dist(f,\cG)\le\varepsilon_0$ can be written as in \eqref{eq:normalform}, where $U=e^{i\theta}\rho(z_0)D_bC_c$ is a symmetry and $h\perp h_0,h_1,h_2$ with $\|h\|_2\le r_0$.
\item[$(b)$] \emph{Quadratic lower bound.} For every such $h$ and every real $q$ with $|q-4|\le\eta_0$,
\begin{equation}\label{eq:coercivity}
\frac2q-I_q(f_h)\ge c_0\|h\|_2^2,\qquad c_0=\frac12 .
\end{equation}
\end{enumerate}
In the situation of $(a)$ we also have $\frac2q-I_q(f)=\frac2q-I_q(f_h)$, because $I_q(Uf_h)=I_q(f_h)$ by \eqref{eq:covariance}.
\end{proposition}

\begin{proof}
We first prove $(a)$. Let $f$ be a unit function with $\dist(f,\cG)\le\varepsilon_0\le\frac12$. For unit functions $f$ and $G$ we have $\|f-G\|_2^2=2-2\Rea\langle f,G\rangle$. So a Gaussian nearest to $f$ is one that maximizes $\Rea\langle f, G\rangle$ over $G\in\cG$, and one can show that such a $G$ exists. Write it as $U_0g$ with a symmetry $U_0=e^{i\theta}\rho(z_0)D_bC_c$. Since $U_0$ is unitary and maps $\cG$ onto itself, replacing $f$ by $U_0^{-1}f$, we may assume that $g$ itself is a Gaussian nearest to $f$. By the formula for $\|f-G\|_2^2$, this means that $\Rea\langle f,G\rangle\le\Rea\langle f,g\rangle$ for every $G\in\cG$. We apply this to $G=\gamma(s)$, where $\gamma(s)$ is one of the curves $e^{is}g$, $\rho(s,0)g$, $\rho(0,s)g$, $D_sg$, $C_sg$ in $\cG$. These curves are differentiable in $L^2(\R)$, since $g$ is a Schwartz function, and $\gamma(0)=g$. So $\Rea\langle f,\gamma(s)\rangle$ is largest at $s=0$, and $\Rea\langle f,\gamma'(0)\rangle=0$. With $h_1=2\sqrt\pi\,t\,g$ and $h_2=\sqrt2(2\pi t^2-\frac12)g$, the five derivatives $\gamma'(0)$ are
\begin{equation*}
\begin{gathered}
ig,\qquad -g'=\sqrt\pi\,h_1,\qquad 2\pi i\,t\,g=i\sqrt\pi\,h_1,\\
\Bigl(\frac12-2\pi t^2\Bigr)g=-\frac{h_2}{\sqrt2},\qquad i\pi t^2g=\frac{i\,h_2}{2\sqrt2}+\frac{i\,g}4 .
\end{gathered}
\end{equation*}
Since $\Rea\langle f,i\psi\rangle=\operatorname{Im}\langle f,\psi\rangle$ for every $\psi\in L^2(\R)$, the first of these five conditions says that $\mu\defi \langle f,g\rangle$ is real. The second and third say that $\langle f,h_1\rangle=0$, and the last two, together with the first, say that $\langle f,h_2\rangle=0$. Moreover $\dist(f,\cG)^2=\|f-g\|_2^2=2-2\mu$, so $\mu\ge1-\frac12\varepsilon_0^2>0$. Hence $h\defi f/\mu-g$ is orthogonal to $h_0,h_1,h_2$ and $f=\mu(g+h)$, and $\|f\|_2=1$ gives $\mu=(1+\|h\|_2^2)^{-1/2}$. Thus $f=f_h$ and $\dist(f,\cG)^2=2-2(1+\|h\|_2^2)^{-1/2}$. Solving for $\|h\|_2^2$ with $\tau=\frac12\dist(f,\cG)^2$ gives $\|h\|_2^2=(1-\tau)^{-2}-1$, which is at most $4\tau=2\dist(f,\cG)^2$ when $\tau\le\frac18$, that is, when $\dist(f,\cG)\le\frac12$. So $(a)$ holds with $\varepsilon_0=\min\{\frac12,r_0/\sqrt2\}$, where $r_0\in(0,1]$ is fixed below.

We now turn to $(b)$, and we first consider the exponent four. Let $\omega$ be a unit function orthogonal to $h_0,h_1,h_2$, and for $\varepsilon\in\R$ let $f_\varepsilon=(g+\varepsilon\omega)/\sqrt{1+\varepsilon^2}$. Since $g(\frac{u+v}{\sqrt2})g(\frac{u-v}{\sqrt2})=g(u)g(v)$ by Lemma~\ref{lem:addition},
\begin{equation*}
\begin{gathered}
(1+\varepsilon^2)\,F_{f_\varepsilon}(u,v)=g(u)g(v)+\varepsilon\,V(u,v)+\varepsilon^2F_\omega(u,v),\\
V(u,v)=\omega\Bigl(\frac{u+v}{\sqrt2}\Bigr)g\Bigl(\frac{u-v}{\sqrt2}\Bigr)+g\Bigl(\frac{u+v}{\sqrt2}\Bigr)\omega\Bigl(\frac{u-v}{\sqrt2}\Bigr).
\end{gathered}
\end{equation*}
By Proposition~\ref{prop:fourth}, $\frac12-I_4(f_\varepsilon)$ is one quarter of the integral of the squared $2\times2$ minors of $F=F_{f_\varepsilon}$. The minors vanish for $g(u)g(v)$, so they equal $\varepsilon$ times
\begin{equation*}
N=g(u_1)g(v_1)V(u_2,v_2)+g(u_2)g(v_2)V(u_1,v_1)-g(u_1)g(v_2)V(u_2,v_1)-g(u_2)g(v_1)V(u_1,v_2),
\end{equation*}
up to an error $O(\varepsilon^2)$ in $L^2(\R^4)$, uniformly in $\omega$, since $\|V\|_2\le2$ and $\|F_\omega\|_2=1$. If $V=\phi(u)g(v)$ or $V=g(u)\phi(v)$ for some $\phi\in L^2(\R)$, a direct computation gives $N=0$. This reflects the fact that $(g+\varepsilon\phi)(u)\,g(v)$ is still a product. So $N$ only depends on the part $V^\perp$ of $V$ that is orthogonal to $g$ in each variable. The four terms of $N$ are then orthogonal in $L^2(\R^4)$, because each is $g$ in two of the variables times $V^\perp$ in the other two, and $V^\perp$ is orthogonal to $g$ in each variable. Hence $\|N\|_2^2=4\|V^\perp\|_2^2$ and
\begin{equation*}
\frac12-I_4(f_\varepsilon)=\varepsilon^2\|V^\perp\|_2^2+O(\varepsilon^3).
\end{equation*}
To compute $V^\perp$, take $\omega=h_n$. By the addition formula, $V=2^{1-n/2}\sum_{j\ \mathrm{even}}\sqrt{\binom nj}\,h_{n-j}(u)h_j(v)$, and $V^\perp$ consists of the terms with $j\ge2$ and $n-j\ge1$. Since the even binomial coefficients add up to $2^{n-1}$,
\begin{equation*}
\|V^\perp\|_2^2=2-2^{2-n}\bigl(1+\mathbf 1_{n\ \mathrm{even}}\bigr).
\end{equation*}
This vanishes for $n=1,2$, in accordance with the proof of $(a)$, where $h_1$ and $h_2$ appear as derivatives at $g$ of curves in $\cG$, and it is at least $\frac32$ for $n\ge3$. For different $n$, the functions $V^\perp$ are orthogonal, since they lie in the span of the functions $h_i(u)h_j(v)$ with $i+j=n$. So $\|V^\perp\|_2^2\ge\frac32$ for every unit function $\omega\perp h_0,h_1,h_2$. Choosing $r_0\in(0,1]$ small enough, we get $\frac12-I_4(f_\varepsilon)\ge\varepsilon^2$ for $|\varepsilon|\le r_0$.

It remains to pass to the exponents near four. With $\omega$ and $f_\varepsilon$ as above, we write $A_\varepsilon=A_{f_\varepsilon}$ and $J_q(\varepsilon)=\frac2q-I_q(f_\varepsilon)$. Then $J_q(0)=0$, since $I_q(g)=\frac2q$, and $J_q'(0)=0$. Indeed, $A_\varepsilon=a+\varepsilon\dot A_\omega+O(\varepsilon^2)$, so the derivative of $I_q(f_\varepsilon)$ at $\varepsilon=0$ is $q\int a^{q-1}\Rea\dot A_\omega$, which vanishes by the angular cancellation \eqref{eq:angular}. It therefore suffices to compare the second derivatives of $J_q$ and $J_4$. Fix $z$ and put $\kappa=|A_\varepsilon(z)|^2\in[0,1]$, a smooth function of $\varepsilon$. For $p>2$,
\begin{equation*}
\frac{\dd^2}{\dd\varepsilon^2}\kappa^{p/2}=\frac p2\kappa^{\frac p2-1}\,\kappa''+\frac p2\Bigl(\frac p2-1\Bigr)\kappa^{\frac p2-1}\,\frac{(\kappa')^2}{\kappa},
\end{equation*}
and for $p=4$ both coefficients equal $2\kappa$. For $\kappa\in[0,1]$ the coefficients change by at most $C|q-4|$ when $p$ varies between $4$ and $q$, because their derivatives in $p$ are bounded, as $\kappa^{3/4}|\log\kappa|\le1$. Moreover $(\kappa')^2\le4\kappa|A_\varepsilon'|^2$ and $|\kappa''|\le2|A_\varepsilon'|^2+2|A_\varepsilon||A_\varepsilon''|$. Since $A_\varepsilon$ is a combination of $a$, $\dot A_\omega$ and $A_\omega$ with coefficients depending smoothly on $\varepsilon$, Moyal's formula gives $\|A_\varepsilon\|_2=1$ and $\|A_\varepsilon'\|_2+\|A_\varepsilon''\|_2\le C$ for $|\varepsilon|\le1$. Integrating in $z$, we obtain $|J_q''(\varepsilon)-J_4''(\varepsilon)|\le K_1|q-4|$ for $|\varepsilon|\le1$, with an absolute constant $K_1$.\footnote{The same bounds show that the first and second derivatives in $\varepsilon$ of $|A_\varepsilon|^p$ are dominated by a fixed integrable function, which justifies differentiating under the integral sign. At points where $A_\varepsilon=0$ the second derivative of $|A_\varepsilon|^p$ vanishes, because $p>2$.} By Taylor's formula and the bound at the exponent four, for $|\varepsilon|\le r_0$,
\begin{equation*}
J_q(\varepsilon)\ge J_4(\varepsilon)-\frac12K_1|q-4|\,\varepsilon^2\ge\Bigl(1-\frac12K_1|q-4|\Bigr)\varepsilon^2\ge\frac12\varepsilon^2
\end{equation*}
if $|q-4|\le\eta_0\defi \min\Bigl\{\frac12,\frac1{K_1}\Bigr\}$. With $\varepsilon=\|h\|_2$ and $\omega=h/\|h\|_2$ this is $(b)$, and for $h=0$ there is nothing to prove.
\end{proof}

\subsection{From the plane to the disk}\label{subsec:disk}

In this subsection we prove Proposition~\ref{prop:four}. We first split the deficit on the disk into three terms, then study each of them, and finally combine the estimates.

\subsubsection{The deficit on the disk}\label{subsec:plan}

Fix $q$ near four and $L$ large. We must show that every unit function $f$ with
\begin{equation}\label{eq:large}
\int_{B_L}|A_f|^q\ge\int_{B_L}a^q
\end{equation}
belongs to $\cO$. Put
\begin{equation}\label{eq:T0}
\Lambda=\frac{\pi L^2}2,\qquad \cT_0=\int_{B_L^c}a^q=\frac2q\,e^{-q\Lambda},
\end{equation}
where $B_L^c=\R^2\setminus B_L$, so that $\cT_0$ is the integral of $a^q$ outside the disk, computed in polar coordinates. Writing $\int_{B_L}=\int_{\R^2}-\int_{B_L^c}$ for $f$ and for $g$, and using $I_q(g)=2/q$, we see that \eqref{eq:large} is equivalent to
\begin{equation}\label{eq:wholeplane}
\Bigl(\frac2q-I_q(f)\Bigr)+\int_{B_L^c}|A_f|^q\le \cT_0 .
\end{equation}
The second term on the left is nonnegative. Hence $\frac2q-I_q(f)\le \cT_0$ for a function satisfying \eqref{eq:large}, and $\cT_0$ is exponentially small as $L\to\infty$. The first term is nonnegative too, by Lieb's inequality \cite{Lieb90}, but we do not use this fact.

Suppose that $f=Uf_h$ is a decomposition as in Proposition~\ref{prop:decomposition}$(a)$, where the symmetry $U=e^{i\theta}\rho(z_0)D_bC_c$ has parameters $\theta,b,c\in\R$ and $z_0\in\R^2$. By \eqref{eq:shiftA} and \eqref{eq:dilation}, $A_f(z)=e^{i\ell(z)}A_{f_h}(Sz)$, where $\ell$ is a real linear form and $S(x,\xi)=(e^bx,e^{-b}\xi-ce^bx)$, so that $S\in\mathrm{SL}_2(\R)$. The image $E=S(B_L)$ is an ellipse of area $\pi L^2$ with semi-axes $Le^{-s}\le Le^{s}$, where $s\ge0$. Let $\cT_E=\int_{E^c}a^q$, where $E^c=\R^2\setminus E$. The change of variables $w=Sz$ maps $B_L$ onto $E$, and together with $\int_{B_L}a^q=\frac2q-\cT_0$ it gives
\begin{equation}\label{eq:deficit-split}
\int_{B_L}a^q-\int_{B_L}|A_f|^q=\Bigl(\frac2q-I_q(f_h)\Bigr)+\bigl(\cT_E-\cT_0\bigr)+\Bigl(\int_{E^c}|A_{f_h}|^q-\cT_E\Bigr).
\end{equation}
The first term is the deficit on the plane and depends only on $h$. The second term compares the integrals of $a^q$ outside $E$ and outside $B_L$, and depends only on the shape of $E$. The third term involves both $h$ and $E$.

The proof of Proposition~\ref{prop:four} has two parts. First, by \eqref{eq:wholeplane} the deficit $\frac2q-I_q(f)$ over the plane is at most $\cT_0$. Since $q$ is close to four, the stability theorem in Proposition~\ref{prop:neuman} then shows that every unit function satisfying \eqref{eq:large} is close to $\cG$, so it has a decomposition as in Proposition~\ref{prop:decomposition}$(a)$. Proposition~\ref{prop:decomposition}$(b)$ gives $c_0\|h\|_2^2\le \cT_0$, and the second term of \eqref{eq:wholeplane} shows that $E$ is close to the disk $B_L$, in the sense that $L^2s\le1$. This localization is Proposition~\ref{prop:localization}.

Second, we estimate the three terms of \eqref{eq:deficit-split}. The first term is at least $c_0\|h\|_2^2$ by Proposition~\ref{prop:decomposition}$(b)$. The integral of $a^q$ outside an ellipse is larger than outside the disk of the same area, and Lemma~\ref{lem:shape} shows that the second term is at least a constant times $(L^2s)^2e^{-q\Lambda}$. By the angular cancellation, the third term is small compared with the first two, and Lemma~\ref{lem:exterior} makes this precise. So the deficit on the disk is at least a constant times $\|h\|_2^2+(L^2s)^2e^{-q\Lambda}$. Since it is not positive, $h=0$ and $s=0$, which means that $f\in\cO$.
In the rest of this subsection $q$ is a real number with $|q-4|\le\frac12$, and $\Lambda$, $\cT_0$ are as in \eqref{eq:T0}. An absolute constant is a positive number that does not depend on $q$, $L$ or $f$, and $C$ denotes an absolute constant whose value may change from one occurrence to the next.

\subsubsection{Integrals of \texorpdfstring{$a^q$}{a\textasciicircum q} outside ellipses}

Let $E$ be a centered ellipse of area $\pi L^2$ with semi-axes $Le^{-s}\le Le^{s}$, where $s\ge0$, and let $\cT_E=\int_{E^c}a^q$. Since $a$ is radial, $\cT_E$ depends only on the shape of $E$, and we may rotate $E$ so that its minor axis lies on the first coordinate axis, $E=\{(x,\xi)\mid e^{2s}x^2+e^{-2s}\xi^2<L^2\}$. In polar coordinates $(x,\xi)=r(\cos\theta,\sin\theta)$ the boundary of $E$ is $r=r_E(\theta)$, where
\begin{equation}\label{eq:ellipse}
r_E(\theta)^2=\frac{L^2}{D(\theta)},\qquad D(\theta)=\cosh(2s)+\sinh(2s)\cos(2\theta),
\end{equation}
because $e^{2s}\cos^2\theta+e^{-2s}\sin^2\theta=D(\theta)$. Integrating $a^q=e^{-\pi qr^2/2}$ in $r$ from $r_E(\theta)$ to $\infty$, we get
\begin{equation}\label{eq:TE}
\cT_E=\frac2q\avg_\theta e^{-\frac{\pi q}2r_E(\theta)^2},\qquad \avg_\theta\Psi=\frac1{2\pi}\int_0^{2\pi}\Psi(\theta)\dd\theta .
\end{equation}
For $s=0$ this is $\cT_0$.

Since $a^q$ is radially decreasing and $E$ has the same area as $B_L$, the bathtub principle \cite[Theorem~1.14]{LiebLoss} gives $\cT_E\ge\cT_0$. The next lemma makes this comparison quantitative. For nearly circular ellipses $\cT_E-\cT_0$ is at least a constant times $(L^2s)^2\cT_0$, by the convexity of the exponential function, and for very eccentric ellipses a cruder bound suffices.

\begin{lemma}[Equal-area ellipses]\label{lem:shape}
Let $L>0$, $q>0$, and let $E$ and $\cT_E$ be as above.
\begin{enumerate}
\item[$(a)$] $\cT_E\ge\frac{\cT_0}3\exp\bigl(q\Lambda\frac s{1+s}\bigr)$.
\item[$(b)$] If $L\ge2$ and $L^2s\le1$, every $z\in E^c\cup(E\triangle B_L)$ satisfies $|z|^2\ge L^2-4$, and $|E\triangle B_L|\le4\pi L^2s$.
\item[$(c)$] If moreover $q\in[\frac72,\frac92]$, then $\cT_E-\cT_0\ge c_1(L^2s)^2e^{-q\Lambda}$, where $c_1$ is an absolute constant.
\end{enumerate}
\end{lemma}
\begin{proof}
For $(a)$, consider the set where $\cos(2\theta)\ge\frac12$, which has relative measure $\frac13$. There we have $D(\theta)\ge\cosh(2s)+\frac12\sinh(2s)\ge1+s$, hence $\frac{\pi q}2r_E(\theta)^2\le\frac{q\Lambda}{1+s}$. Keeping only these directions in \eqref{eq:TE}, we get
\begin{equation*}
\cT_E\ge\frac13\cdot\frac2q\,e^{-q\Lambda/(1+s)}=\frac{\cT_0}3\exp\Bigl(q\Lambda\frac s{1+s}\Bigr).
\end{equation*}
For $(b)$, put $X(\theta)=r_E(\theta)^2-L^2=L^2\bigl(D(\theta)^{-1}-1\bigr)$. Since $L\ge2$, we have $s\le\frac14$. As $\theta$ varies, $D(\theta)$ ranges over $[e^{-2s},e^{2s}]$, so $|D^{-1}-1|\le e^{2s}-1\le2se^{2s}\le4s$, and
\begin{equation}\label{eq:X}
|X(\theta)|\le4L^2s\le4 .
\end{equation}
For $z=r(\cos\theta,\sin\theta)$ in $E^c$ we have $r\ge r_E(\theta)$, so $r^2\ge L^2-4$. A point of $E\triangle B_L$ lies either outside $B_L$ or outside $E$, which gives the first assertion of $(b)$. In polar coordinates, $|E\triangle B_L|=\int_0^{2\pi}\frac12|r_E(\theta)^2-L^2|\dd\theta\le4\pi L^2s$.

For $(c)$, note first that $\frac12\int_0^{2\pi}r_E(\theta)^2\dd\theta=|E|=\pi L^2$, so $\avg_\theta X=0$. Next, using that $\avg_\theta\cos(2\theta)=0$ and $\avg_\theta\cos^2(2\theta)=\frac12$,
\begin{equation*}
\avg_\theta(D-1)^2=(\cosh(2s)-1)^2+\frac12\sinh^2(2s)\ge2s^2 ,
\end{equation*}
and since $X=L^2(1-D)/D$ with $D\le e^{2s}\le e^{1/2}$, we get 
\begin{equation*}
   \avg_\theta X^2\ge e^{-1}L^4\avg_\theta(D-1)^2\ge\frac12(L^2s)^2. 
\end{equation*}
By \eqref{eq:TE}, $\cT_E=\cT_0\avg_\theta e^{-\lambda X}$ with $\lambda=\frac{\pi q}2$. Since $|X|\le4$ by \eqref{eq:X}, Taylor's formula with the Lagrange remainder gives $e^{-\lambda X}\ge1-\lambda X+\frac12\lambda^2e^{-4\lambda}X^2$, and $\frac12\lambda^2e^{-4\lambda}$ is bounded below by an absolute constant, because $\lambda$ lies in the compact interval $[\frac{7\pi}4,\frac{9\pi}4]$. Averaging and using $\avg_\theta X=0$, we find that $\cT_E/\cT_0-1$ is at least an absolute constant times $\avg_\theta X^2$, hence times $(L^2s)^2$. Multiplying by $\cT_0=\frac2qe^{-q\Lambda}$ gives $(c)$.
\end{proof}

\subsubsection{Localization}\label{subsec:localization}

The next proposition is the first part of the proof described in Section~\ref{subsec:plan}.

\begin{proposition}[Localization]\label{prop:localization}
There are absolute constants $L_0\ge2$ and $\eta\in(0,\eta_0]$, with $\eta_0$ as in Proposition~\ref{prop:decomposition}, such that the following holds for $L\ge L_0$ and $|q-4|\le\eta$. Every unit function $f$ satisfying \eqref{eq:large} has a decomposition $f=Uf_h$ as in Proposition~\ref{prop:decomposition}$(a)$, with $\|h\|_2\le r_0$, so that $A_f(z)=e^{i\ell(z)}A_{f_h}(Sz)$ with $\ell$ and $S$ as above. Let $E=S(B_L)$, an ellipse of area $\pi L^2$ with semi-axes $Le^{-s}\le Le^{s}$, $s\ge0$. Then
\begin{equation}\label{eq:size}
c_0\|h\|_2^2\le \cT_0,\qquad \int_{E^c}|A_{f_h}|^q\le \cT_0,\qquad L^2s\le1 .
\end{equation}
\end{proposition}

\begin{proof}
We first show that $f$ has a decomposition. For $\tau\in[0,1]$ the mean value theorem applied to the function $p\mapsto\tau^p$ gives $|\tau^q-\tau^4|\le|q-4|\,\tau^2\sup_{v\ge3/2}\tau^v|\log\tau|\le\frac14|q-4|\,\tau^2$. Since $|A_f|\le1$ and $\int|A_f|^2=1$, it follows that $|I_q(f)-I_4(f)|\le\frac14|q-4|$. Together with $|\frac2q-\frac12|\le\frac17|q-4|$ and \eqref{eq:wholeplane}, whose second term is nonnegative, this gives
\begin{equation*}
\frac12-I_4(f)\le\Bigl(\frac2q-I_q(f)\Bigr)+\frac12|q-4|\le \cT_0+\frac12|q-4| .
\end{equation*}
Let $\varepsilon_0$ be as in Proposition~\ref{prop:decomposition}, let $\delta$ be given by Proposition~\ref{prop:neuman} for $\varepsilon=\varepsilon_0$, choose $\eta=\min\{\eta_0,\delta\}$, and choose $L_0\ge2$ so large that $\cT_0<\frac\delta2$ for $L\ge L_0$, which is possible because $\cT_0\le e^{-3\Lambda}$. Then $\frac12-I_4(f)<\delta$, so $\dist(f,\cG)<\varepsilon_0$ by Proposition~\ref{prop:neuman}, and Proposition~\ref{prop:decomposition} gives the decomposition $f=Uf_h$ with $\|h\|_2\le r_0$ and
\begin{equation*}
c_0\|h\|_2^2\le\frac2q-I_q(f_h)=\frac2q-I_q(f)\le \cT_0 .
\end{equation*}
In particular, the first term in \eqref{eq:wholeplane} is nonnegative, so the second is at most $\cT_0$. The change of variables $w=Sz$, of Jacobian one, maps $B_L^c$ onto $E^c$, so $\int_{B_L^c}|A_f|^q=\int_{E^c}|A_{f_h}|^q$. This proves the first two bounds in \eqref{eq:size}.

Next we show that $\cT_E$ is at most $2\cT_0$. Since $A_{f_h}-a=A_{f_h-g,f_h}+A_{g,f_h-g}$, the bound \eqref{eq:bilinear} gives $\|A_{f_h}-a\|_{L^q(\R^2)}\le2\|f_h-g\|_2$, and $\|f_h-g\|_2^2=2-2(1+\|h\|_2^2)^{-1/2}\le\|h\|_2^2$. By Minkowski's inequality in $L^q(E^c)$ and the first two bounds in \eqref{eq:size},
\begin{equation*}
\cT_E^{1/q}\le\Bigl(\int_{E^c}|A_{f_h}|^q\Bigr)^{1/q}+\|A_{f_h}-a\|_{L^q(\R^2)}\le \cT_0^{1/q}+2c_0^{-1/2}\cT_0^{1/2}=\cT_0^{1/q}\bigl(1+2c_0^{-1/2}\cT_0^{\frac12-\frac1q}\bigr).
\end{equation*}
Since $q\ge\frac72$, the exponent $\frac12-\frac1q$ is bounded below by a positive constant, so the bracket tends to one as $L\to\infty$, uniformly in $q$. Increasing $L_0$ we get $\cT_E\le2\cT_0$.

Finally, this bound controls the shape of $E$. By Lemma~\ref{lem:shape}$(a)$ and $\cT_E\le2\cT_0$, we have $\frac{\cT_0}3\exp\bigl(q\Lambda\frac s{1+s}\bigr)\le2\cT_0$, that is, $q\Lambda\frac s{1+s}\le\log6$. Hence $L^2\frac s{1+s}\le\frac{2\log6}{\pi q}\le\frac13$. Since $L\ge2$, it follows that $\frac s{1+s}\le\frac1{12}$, so $s\le1$, and then $L^2s\le\frac13(1+s)\le1$.
\end{proof}

\subsubsection{The integral of \texorpdfstring{$|A_{f_h}|^q$}{|A|\textasciicircum q} outside an ellipse}

The third term of \eqref{eq:deficit-split} compares the integrals of $|A_{f_h}|^q$ and of $a^q$ outside $E$. To first order in $h$, their difference is the integral of $qa^{q-1}\Rea\dot A_h$ over $E^c$. The function $\dot A_h$ is not small compared with $a$ outside the disk, so a direct estimate would give an error of order $\|h\|_2e^{-(q-1)\Lambda}$, which is not bounded by a small multiple of $\|h\|_2^2$ when $\|h\|_2$ is small. The angular cancellation says that the same integral over $B_L^c$ vanishes. So only the symmetric difference of $E$ and $B_L$ contributes, and its area is of order $L^2s$.

\begin{lemma}[The integral outside an ellipse]\label{lem:exterior}
There is an absolute constant $K_2$ with the following property. Let $q\in[\frac72,\frac92]$, let $E$ be a centered ellipse of area $\pi L^2$ with semi-axes $Le^{-s}\le Le^{s}$, where $L\ge2$ and $L^2s\le1$, let $h\perp g$, and let $f_h=(g+h)/\sqrt{1+\|h\|_2^2}$. Then
\begin{equation}\label{eq:tail}
\int_{E^c}|A_{f_h}|^q\ge \cT_E-K_2\bigl(\|h\|_2\,L^2s+\|h\|_2^2\bigr)e^{-(q-1)\Lambda}.
\end{equation}
\end{lemma}

\begin{proof}
Expanding $A_{f_h}=A_{f_h,f_h}$ and using $A_g=a$, we get
\begin{equation*}
A_{f_h}=\frac{a+\dot A_h+A_h}{1+\|h\|_2^2},\qquad\text{so}\qquad A_{f_h}-a=\frac{\dot A_h+A_h-\|h\|_2^2\,a}{1+\|h\|_2^2}.
\end{equation*}
At every point we have $|A_{f_h}|\ge|\Rea A_{f_h}|$ and $a>0$. The function $\tau\mapsto|\tau|^q$ on $\R$ is convex, so it lies above its first-order Taylor polynomial at $\tau=a$. Applied at $\tau=\Rea A_{f_h}$, this gives $|A_{f_h}|^q\ge a^q+qa^{q-1}\Rea(A_{f_h}-a)$. Integrating over $E^c$,
\begin{equation*}
\int_{E^c}|A_{f_h}|^q\ge \cT_E+\frac q{1+\|h\|_2^2}\Bigl(\int_{E^c}a^{q-1}\Rea\dot A_h+\int_{E^c}a^{q-1}\Rea\bigl(A_h-\|h\|_2^2a\bigr)\Bigr).
\end{equation*}
By Lemma~\ref{lem:shape}$(b)$, every $z$ in $E^c\cup(E\triangle B_L)$ satisfies $|z|^2\ge L^2-4$, so there we can conclude that $a^{q-1}=e^{-\pi(q-1)|z|^2/2}\le Ce^{-(q-1)\Lambda}$, and
\begin{equation*}
\int_{E^c}a^{q-1}\le\int_{\{|z|^2\ge L^2-4\}}a^{q-1}\le Ce^{-(q-1)\Lambda}.
\end{equation*}
Since $|A_h|\le\|h\|_2^2$ and $a\le1$, the second integral in the bracket is at most $C\|h\|_2^2e^{-(q-1)\Lambda}$ in absolute value. For the first, $h\perp g$ and the angular cancellation \eqref{eq:angular} applied to the radial integrable function $a^{q-1}\mathbf 1_{B_L^c}$ give $\int_{B_L^c}a^{q-1}\dot A_h=0$. Hence
\begin{equation*}
\int_{E^c}a^{q-1}\Rea\dot A_h=\int_{\R^2}\bigl(\mathbf 1_{E^c}-\mathbf 1_{B_L^c}\bigr)a^{q-1}\Rea\dot A_h ,
\end{equation*}
and $|\mathbf 1_{E^c}-\mathbf 1_{B_L^c}|=\mathbf 1_{E\triangle B_L}$. Since $|\dot A_h|\le2\|h\|_2$ and $|E\triangle B_L|\le4\pi L^2s$ by Lemma~\ref{lem:shape}$(b)$, this integral is at most $C\|h\|_2L^2s\,e^{-(q-1)\Lambda}$ in absolute value. Since $\frac q{1+\|h\|_2^2}\le\frac92$, collecting the bounds gives \eqref{eq:tail}.
\end{proof}

\subsubsection{Proof of Proposition~\ref{prop:four}}\label{subsec:conclusion}

We now combine the three estimates.

\begin{proof}[Proof of Proposition~\ref{prop:four}]
Let $L_0$ and $\eta$ be as in Proposition~\ref{prop:localization}, let $L\ge L_*\ge L_0$, with $L_*$ chosen below, let $|q-4|\le\eta$, and let $f$ be a unit function satisfying \eqref{eq:large}. By the bound $L^2s\le1$ in \eqref{eq:size} and $L\ge L_0\ge2$, Lemmas~\ref{lem:shape} and~\ref{lem:exterior} apply to $E$ and to $h$. Inserting into the three terms of \eqref{eq:deficit-split} the quadratic lower bound \eqref{eq:coercivity} on the plane, the lower bound of Lemma~\ref{lem:shape}$(c)$ for ellipses and the bound \eqref{eq:tail} outside $E$, we find that the deficit $\int_{B_L}a^q-\int_{B_L}|A_f|^q$ is at least
\begin{equation*}
c_0\|h\|_2^2+c_1(L^2s)^2e^{-q\Lambda}-K_2\|h\|_2^2e^{-(q-1)\Lambda}-K_2\|h\|_2\,L^2s\,e^{-(q-1)\Lambda}.
\end{equation*}
Since $q-1\ge\frac52$, we can choose $L_*$ so large that $K_2e^{-(q-1)\Lambda}\le\frac{c_0}4$ for $L\ge L_*$ and all $q$ with $|q-4|\le\eta$. Then the third term is at most a quarter of the first. For the fourth term we use $2\|h\|_2\,L^2s\,e^{-q\Lambda/2}\le\|h\|_2^2+(L^2s)^2e^{-q\Lambda}$, which gives
\begin{equation*}
K_2\|h\|_2\,L^2s\,e^{-(q-1)\Lambda}=K_2e^{-(\frac q2-1)\Lambda}\,\|h\|_2\,L^2s\,e^{-q\Lambda/2}\le\frac12K_2e^{-(\frac q2-1)\Lambda}\Bigl(\|h\|_2^2+(L^2s)^2e^{-q\Lambda}\Bigr).
\end{equation*}
Since $\frac q2-1\ge\frac34$, we may increase $L_*$ so that $\frac12K_2e^{-(\frac q2-1)\Lambda}\le\min\{\frac{c_0}4,\frac{c_1}2\}$ for $L\ge L_*$. Then
\begin{equation}\label{eq:closing}
\int_{B_L}a^q-\int_{B_L}|A_f|^q\ge\frac{c_0}2\|h\|_2^2+\frac{c_1}2(L^2s)^2e^{-q\Lambda}.
\end{equation}
The left side is not positive, by \eqref{eq:large}. Hence $h=0$ and $s=0$. Since $s=0$, the ellipse $E=S(B_L)$ is the disk $B_L$, so $S$ is an orthogonal matrix. The matrix of $S(x,\xi)=(e^bx,e^{-b}\xi-ce^bx)$ is lower triangular with positive diagonal entries, so $S$ is the identity, that is, $b=c=0$. Since moreover $h=0$, we obtain $f=Ug=e^{i\theta}\rho(z_0)g\in\cO$. Conversely every $f\in\cO$ satisfies $|A_f|=a$. So for $L\ge L_*$ and $|q-4|\le\eta$ every unit function $f\notin\cO$ satisfies $\int_{B_L}|A_f|^q<\int_{B_L}a^q$, which is Proposition~\ref{prop:four}.
\end{proof}

\begin{remark}\label{rem:constants}
The thresholds $L_*$ and $\eta$ are not explicit, because the $\delta$ of Proposition~\ref{prop:neuman} comes from Neuman's theorem, which is proved by a compactness argument. The other constants of this subsection could be computed, but the argument uses only their existence. What matters are the exponents. The mixed term in \eqref{eq:tail} is of order $\|h\|_2L^2s\,e^{-(q-1)\Lambda}$, which is $e^{-(\frac q2-1)\Lambda}$ times the geometric mean of the two quadratic terms $\|h\|_2^2$ and $(L^2s)^2e^{-q\Lambda}$. The argument also needs $q$ to stay away from two, for two reasons. The stability theorem is available only at $q=4$, and the absorption of the mixed term in the proof above needs $e^{-(\frac q2-1)\Lambda}$ to be small, that is, $(q-2)\Lambda$ large.
\end{remark}

\subsection{Even exponents}\label{subsec:even}
We conclude with the proof of Corollary~\ref{cor:even}.
\begin{proof}[Proof of Corollary~\ref{cor:even}]
By Lemma~\ref{lem:exchange} with $q=2$, it suffices to prove the case $p=2$ on every disk, with its equality cases. This is the one-dimensional case of Nicola's theorem \cite[Theorem~1]{Nicola}, which gives \eqref{eq:main} for $p=2$ on every centered disk, with equality among unit functions exactly for $f\in\cO$. Homogeneity gives the result for arbitrary $f\in L^2(\R)$.
\end{proof}

\end{document}